\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=25mm]{geometry}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfusetitle]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Finite Abel shifts and the o-minimal two-group question}
\author{Etsuo Kato}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give a negative answer to the o-minimal two-group question of Miller and Starchenko. For any real \(q\), let \(B\) be a real analytic Abel coordinate with positive derivative for \(x\mapsto e^x-q\) near infinity. We expand the real exponential field by all restricted analytic functions and the family \(B^{-1}(B(x)+u)\) with \(0\le u\le1\). This structure is o-minimal, and every definable unary function is eventually bounded in absolute value by some fixed iterate of the exponential. We use this bound to show that expanding the real exponential field by equality of differences of \(B\) yields an o-minimal structure defining a continuous ordered group on the line with no definable isomorphism to addition. For each fixed \(q\), varying \(B\) gives continuum many such structures, no two of which admit a common o-minimal expansion.

\end{abstract}

\section{The question and the construction}\label{the-question-and-the-construction}

Miller and Starchenko \cite{MSt} ask whether every ordered group on the real line definable in an o-minimal expansion of the real exponential field is definably isomorphic there to addition. By \cite{MS98} there are at most two continuous definable group laws up to definable isomorphism in this setting. One can always adjoin an order-preserving isomorphism to addition while preserving o-minimality \cite{PSS00,MSt}. The question is whether the original structure already defines one.

\textbf{Notation and terminology.} We allow real parameters unless stated otherwise. Write \(\mathbb R_{\mathrm{an}}\) for the ordered real field expanded by all restricted analytic functions, \(\mathbb R_{\exp}\) for the ordered real field expanded by the exponential function, and \(\mathbb R_{\mathrm{an},\exp}\) for the expansion by both. A restricted analytic function agrees on \([-1,1]^d\) with a real analytic function on a neighborhood of that cube and is zero elsewhere.

An expansion is \emph{exponentially bounded} if every definable unary function on a tail is eventually bounded in absolute value by some fixed iterate of \(\exp\). A unary function is \emph{transexponential} if it eventually exceeds each fixed iterate of \(\exp\). A structure defining such a function is called transexponential. A set is \emph{sparse} if every definable real-valued image of each finite positive power is nowhere dense.

\textbf{The construction.} Set \(E_q(x)=e^x-q\). Suppose \(B\) is real analytic on a neighborhood of a closed right ray mapped into itself by \(E_q\), \(B'>0\) and \(B(E_q(x))=B(x)+1\) on the ray. Let \(X=B^{-1}\). On any closed subray \(I_a=[a,\infty)\) where \(E_q(x)>x\) throughout, put \(b_a(x)=B(x)-B(a)\).

\textbf{Main theorem.} The real exponential field expanded by the relation \(b_a(w)-b_a(x)=b_a(y)-b_a(z)\) on \(I_a^4\), false elsewhere, is o-minimal and gives a negative answer to the question. The group law \(\theta_a^{-1}(\theta_a(t)+\theta_a(u))\) is parameter-free in this expansion. Its external coordinate (an order isomorphism to addition in a larger structure) is \(\theta_a(t)=\operatorname{sgn}(t)b_a(a+|t|)\).

Here \(b_a\) maps the ray onto \([0,\infty)\) since the forward iterates of \(a\) tend to infinity and \(b_a(E_q^{\circ n}(a))=n\).

The proof separates two uses of \(B\). Bounded shifts \(\Phi_B(x,u)=X(B(x)+u)\) recover \(B'\) by differentiation. Integrating in the Pfaffian closure yields an o-minimal upper bound for the difference structure. To exclude a definable group isomorphism we instead code differences by points of a discrete orbit and bounded shifts. The resulting expansion cannot define the rationals. Its construction requires a growth bound \textbf{before} the orbit is named.

\textbf{Range of the parameter and relation to earlier work.} For \(q\le1\) put \(p=0\). For \(q>1\) let \(p\) be the unique positive solution of \(e^p-p=q\). On \((p,\infty)\) the map \(E_q\) is increasing and satisfies \(E_q(x)>x\). The existence of real analytic Abel coordinates with positive derivative on this interval is known for every \(q\) \cite[Lemma 1.4 and Remark 1.7]{CKP}. Moreover, any coordinate given on a sufficiently late ray extends to this interval by \[
 A(x)=B(E_q^{\circ n}(x))-n.
\] Indeed, forward orbits tend to infinity, so a sufficiently large \(n\) works locally in \(x\). The Abel equation makes the local formulas agree, and each is analytic with positive derivative.

For \(q\le1\), \cite[Theorem 1.1 and Corollary 1.2(1)]{CKP} give o-minimality upon adjoining \(A|_{[1,\infty)}\) to \(\mathbb R_{\mathrm{an},\exp}\). For \(q>1\), \cite[Remark 1.3]{CKP} states the corresponding extension with cutoff \(p+1\). On that tail the equation \(A(y)=A(x)+1\) recovers \(E_q(x)\), hence also \(\exp\) as in \cite[Corollary 1.2(1)]{CKP}. Thus in both ranges o-minimality of the bounded shifts and of the difference relation follows by taking reducts, using restricted analytic functions on any remaining compact pieces. This argument gives no exponential bound for the shifts, since the inverse of the full coordinate is transexponential.

The proof of Theorem 3.1 treats all real \(q\) uniformly without appealing to the extension in \cite[Remark 1.3]{CKP}. It establishes exponential boundedness for the finite shifts. This bound allows the orbit construction used to exclude definable isomorphisms in Theorem 5.3, even though the difference structure itself is transexponential.

The finite-shift structure fails closure under asymptotic integration, and its Pfaffian closure is not exponentially bounded (Corollary 5.2). In the difference structure, every definable \(f\) tending to infinity satisfies \(f(E_q(x))>f(x)^N\) eventually for each fixed real \(N>0\) (Corollary 5.4).

By Corollary 5.5, two such constructions admit a common o-minimal expansion exactly when the parameters agree and the coordinates differ by a constant on a tail. The criterion applies even when the two structures name only finite shifts, since these determine the derivatives of the coordinates. A periodic perturbation then yields the family of counterexamples in Corollary 5.6.

\textbf{An alternative construction for \(q>1\).} Set \(\lambda=e^p>1\). For \(L(x)=\log(x+q)\) the holomorphic germ \(H(z)=L(p+z)-p\) has derivative \(\lambda^{-1}\) at zero. Choose \(\lambda^{-1}<r<\lambda^{-1/2}\) and a disk on which \(|H(z)|\le r|z|\). Since \(\lambda H(z)-z=O(z^2)\), consecutive terms of \(\lambda^n H^{\circ n}(z)\) differ by at most \(C(\lambda r^2)^n|z|^2\). Their locally uniform limit \(\kappa(p+z)\) satisfies \(\kappa(p)=0\), \(\kappa'(p)=1\) and \(\kappa(Lx)=\lambda^{-1}\kappa(x)\). For \(x>p\), \(p<Lx<x\) and the iterates tend to \(p\). Hence \(\kappa(x)=\lambda^n\kappa(L^{\circ n}x)\) extends the germ independently of all sufficiently large \(n\), with \(\kappa,\kappa'>0\). Now \(B=\log\kappa/\log\lambda\) works. For example \(q=e-1\) gives \(p=1\).

The proof in §2 adapts the separation and interpolation method of \cite[§§4--6]{CKP} to positive-dimensional regular systems with differences of Abel values. Two features of the count are essential. Lemmas 2.4--2.5 recover iterated logarithms modulo bounded additive errors. Subtraction of a common reference value in each \(E\)-class then saves one free coordinate per class. Section 3 passes to definable sets via \cite{BS}.

Section 4 treats iteration samples over exponentially bounded o-minimal expansions of the real exponential field. For the orbits \(\Omega\) of Theorem 4.1 and base-definable \(F:\mathbb R^d\to\mathbb R\), the closure of \(F(\Omega^d)\) has empty \((d+1)\)-st derived set, and this bound is sharp. Section 5 applies these results to the interpolation and difference relations of \cite{G9}.

\section{Counting growth classes at regular zeros}\label{counting-growth-classes-at-regular-zeros}

We prove the regular-zero estimate used in §3. Only one coordinate is used.

\subsection{The statement and the dimension bound}\label{the-statement-and-the-dimension-bound}

Fix \(q\in\mathbb R\), put \(E=E_q\) and choose \(x_0\) with \(E(x)\ge x+1\) on \([x_0,\infty)\). Suppose \(B\) is analytic on a neighborhood of this ray with \(B'>0\) and \(B\circ E=B+1\) on the ray. Iteration shows that \(B\) is unbounded above. Write \[
 \Phi_B(x,u)=B^{-1}(B(x)+u),\qquad x\ge x_0,\quad 0\le u\le1.
\] Then \(x\le\Phi_B(x,u)\le E(x)\). Put \[
 \varphi(t)=t/\sqrt{1+t^2},\qquad
 \chi(t)=x_0+1+t^2,\qquad \upsilon(t)=t^2/(1+t^2).
\] Our generating family modifies \cite[§7.2]{CKP} by including unrestricted exponentials, finite shifts and derivatives evaluated after shifts, while omitting unrestricted Abel values. Let \(\mathcal H_N\) be the real algebra of functions on \(\mathbb R^N\) generated by the coordinates and the following functions. The letters \(\mu,\nu,\mu_j\) range over all real affine forms, including constants, \(f\) is analytic near \([-1,1]^d\), and \(r\ge1\). \[
\begin{gathered}
 f(\varphi(\mu_1),\ldots,\varphi(\mu_d)),\qquad
 (1+\mu^2)^{-1/2},\qquad e^\mu,\\
 B^{(r)}(\chi(\mu)),\qquad
 \Phi_B(\chi(\mu),\upsilon(\nu)),\qquad
 B^{(r)}(\Phi_B(\chi(\mu),\upsilon(\nu))).
\end{gathered}
\] Let \(\mathcal G_N\) consist of quotients \(P/Q\) with \(P,Q\in\mathcal H_N\) and \(Q\) nowhere zero on \(\mathbb R^N\). In particular, the list does not name the values of \(B\) on the tail.

Work in a nonprincipal ultrapower \(\mathbb F={}^*\mathbb R\) over \(\mathbb N\), extending standard functions, and write \(\mathcal O\) for its finite elements. For positive infinite \(x,y\) put \[
 x\sim_E y\quad\Longleftrightarrow\quad B(x)-B(y)\in\mathcal O.
\] Equivalently, \(x\le E^{\circ j}(y)\) and \(y\le E^{\circ j}(x)\) for some standard \(j\ge0\), by monotonicity and the Abel equation. Write \(c(p)\) for the number of classes represented by the infinite members of the list \(|p_i|,1/|p_i|\), omitting undefined reciprocals.

\textbf{Theorem 2.1 (regular systems).} Let \(0\le k\le N\). If \(p\in\mathbb F^N\) is a common zero of \(N-k\) standard functions in \(\mathcal G_N\) with linearly independent differentials at \(p\), then \[
 c(p)\le k.
\]

We replace evaluations at infinite arguments by extra coordinates in a globally subanalytic system. The number of independent logarithmic magnitudes acquired exceeds the number of extra free coordinates by at least \(c(p)\). We must preserve differential rank even when several arguments nearly coincide.

For a tuple \(\xi\) let \(D(\xi)\) be the field of values at \(\xi\) of standard \(\mathbb R_{\mathrm{an}}\)-definable partial functions with real parameters, evaluated on their domains. It contains every real root in \(\mathbb F\) of a nonzero polynomial over \(D(\xi)\), by selecting the root of a specified ordinal among the distinct real roots. In the additive \(\mathbb Q\)-vector space \(\mathbb F/\mathcal O\) use \([v]\) for a coset and \(\lambda(v)=[\log|v|]\) for \(v\ne0\). Set \[
 V(\xi)=\operatorname{span}_{\mathbb Q}\{\lambda(v):0\ne v\in D(\xi)\},
 \qquad \Delta(\xi)=\dim_{\mathbb Q}V(\xi).
\]

\textbf{Lemma 2.2.} If \(\xi\) in \(b\) variables satisfies \(a\) standard globally subanalytic \(C^1\) equations on a definable open domain with row rank \(a\), then \(\Delta(\xi)\le b-a\).

\emph{Proof.} Fix finitely many nonzero values and take absolute values of their defining functions. On the locus of regular zeros where these functions are defined and positive, apply simultaneous globally subanalytic preparation \cite[Definition 3.8 and Theorem 3.9]{CM}. Each cell has dimension \(e\le b-a\) by the implicit function theorem. In the free coordinates of the cell containing \(\xi\) in the ultrapower, each function is a rational monomial in the absolute values of the same \(e\) nonzero centered coordinates times a unit bounded above and away from zero. Graph coordinates are eliminated in taking the free coordinates. Taking logarithms modulo \(\mathcal O\) gives rank at most \(e\) for the finite list. \(\square\)

We use two rank observations. Adjoining graph variables with an invertible Jacobian in the new variables adds their number to the rank. While keeping the graph equations, we can rewrite other equations by identities on the graph. Their restricted differentials agree on its tangent space, the kernel of the graph rows. If instead new variables are left free and the old rows are replaced, it suffices to give a linear lift \(\mathcal J\) of arbitrary old variations with \(D\widetilde F\,\mathcal J=DF\). Then every relation among the new rows would give the same relation among the old ones.

\subsection{Recovering iterated logarithms from approximate derivatives}\label{recovering-iterated-logarithms-from-approximate-derivatives}

For the rest of §2 put \(L(x)=\log(x+q)\), \(W=-\log B'\) and \(D_r=B^{(r)}/B'\). We abbreviate \(L^{\circ j}\) to \(L^j\) in §2. Let \(s(r,j)\) and \(S(r,j)\) be the signed Stirling numbers of the first kind and the Stirling numbers of the second kind, respectively, defined by changing between falling factorials and powers. For \(r\ge1\), \[
\begin{aligned}
 (x+q)^r B^{(r)}(x)&=\sum_{j=1}^r s(r,j) B^{(j)}(Lx),\\
 B^{(r)}(Lx)&=\sum_{j=1}^r S(r,j)(x+q)^j B^{(j)}(x).
\end{aligned}
 \tag{2.1}
\] The comparisons with \cite[§4]{CKP} below are made under its standing assumption \(q\le1\) (see also \cite[Remark 1.3]{CKP}). We give the arguments on a tail for arbitrary real \(q\). The first identity in (2.1) is \cite[Lemma 4.3]{CKP} evaluated at \(Lx\), and the second is its Stirling inverse. Indeed, \((x+q)d/dx\) differentiates in the variable \(Lx\), and \(B(x)=1+B(Lx)\).

For the decay of the derivatives see \cite[Lemma 4.5(2)]{CKP}, which gives \(B^{(r)}(x)=o(x^{-r})\). We record the estimates needed below together with the normalized limit (2.2).

\textbf{Lemma 2.3.} On a sufficiently large tail, \[
 W(x)=Lx+W(Lx)=Lx+O(L^2x),\qquad B'(x)=x^{-1+o(1)}.
\] For fixed \(r\ge1\) we have \(D_r(x)=O(x^{1-r})\), \(B^{(r)}(x)=O(x^{-r})\), and \[
 \frac{(x+q)^r B^{(r)}(x)}{B'(Lx)}\longrightarrow s(r,1).
 \tag{2.2}
\]

\emph{Proof.} The first-order equation gives the recursion for \(W\). Iterate down to a fixed compact interval, choosing the cutoff so that \(Lx\le x/2\) above it. The sum starting at \(L^2x\) is \(O(L^2x)\) and the last \(W\) is bounded. In particular \(W\to\infty\) and \(B'(x)=B'(Lx)/(x+q)=O(1/x)\). For \(r\ge2\), \[
 D_r(x)=(x+q)^{1-r}\sum_{j=1}^r s(r,j)D_j(Lx).
\] Induct on \(r\), starting with \(D_1=1\). The term in \(D_r(Lx)\) has coefficient at most \(1/2\) far out, and the other terms are bounded. Iteration gives boundedness, and substitution back gives the stated order. Divide the first identity in (2.1) by \(B'(Lx)\) to obtain (2.2). \(\square\)

In \cite[Lemma 4.8 and Corollary 4.9]{CKP}, approximate derivatives yield elements \(e_r\) with \(\log e_r\sim\log^{\circ(r+1)}s\). Relative asymptotics alone do not identify a class in \(\mathbb F/\mathcal O\). Under the hypotheses below we use a polynomial root at each step to control the additive error. Lemma 2.5 also uses \(W(s)\) and the exact first derivative.

\textbf{Lemma 2.4.} Write \(D=D(\xi)\), let \(x\) be positive infinite, and put \(t=Lx\). Suppose \(n\ge2\) and \(J_1,\ldots,J_n\in D\) satisfy \[
 (x+q)^j\big(J_j-B^{(j)}(x)\big)=O(B'(t)t^{1-n})\qquad(1\le j\le n).
 \tag{2.3}
\] Then \([Lx],\ldots,[L^{n-1}x]\in V(\xi)\). No membership assumption on \(x\) is required.

\emph{Proof.} Set \(P_r(Z)=\sum_{j=1}^r S(r,j)Z^jJ_j\) and \(Q(\rho)=P_n((x+q)\rho)/B'(t)\). By (2.2)--(2.3) the coefficients of \(Q\) are infinitesimally close to those of \[
 Q_0(\rho)=\sum_{j=1}^n S(n,j)s(j,1)\rho^j.
\] Now \(Q_0'(1)=\sum_j S(n,j)(-1)^{j-1}j!=(-1)^{n+1}\) by expanding \((-1)^n\) in falling factorials. Also \(Q(1)=D_n(t)+O(t^{1-n})=O(t^{1-n})\). On a fixed interval about \(1\), \(Q'\) has constant sign and absolute value at least \(1/2\). There is a root within \(2|Q(1)|\) of \(1\) by the intermediate value theorem, including the case \(Q(1)=0\). Thus \(P_n\) is nonzero and has a root \(z=(x+q)(1+O(t^{1-n}))\) in \(D\). Hence \(\lambda(z)=[t]\).

For \(r<n\), put \(J'_r=P_r(z)\). Each scaled summand at \(x+q\) is \(O(B'(t))\), so (2.1) gives \[
 J'_r-B^{(r)}(t)=O(B'(t)t^{1-n}),\qquad
 \frac{(t+q)^r(J'_r-B^{(r)}(t))}{B'(Lt)}
       =O(t^{r-n})=o((Lt)^{2-n}).
\] This reestablishes (2.3) at \(t\) with \(n-1\) when \(n>2\). Iteration proves the lemma. \(\square\)

\textbf{Lemma 2.5.} Suppose \(s\in D(\xi)\) is positive infinite and \(w=W(s),a_1,\ldots,a_d\) belong to \(D(\xi)\), where \(d\ge1\), \[
 a_1=B'(s),\qquad a_j=B^{(j)}(s)+O(s^{-d-1})\quad(2\le j\le d).
\] Then \(V(\xi)\) contains \[
 [W(s)],\quad [Ls],\quad [L^2s],\quad\ldots,\quad[L^{d+1}s].
 \tag{2.4}
\]

\emph{Proof.} Set \(t=Ls\), \(v=Lt\). The first three classes come from \(1/a_1,s+q,w+q\), since \(w=t+O(v)\). This suffices for \(d=1\). Otherwise apply the second formula in (2.1) twice, using quantities in the field, \[
 J_r=\sum_{j=1}^r S(r,j)(s+q)^j a_j,\qquad
 K_r=\sum_{j=1}^r S(r,j)(w+q)^j J_j\qquad (1\le r\le d).
\] We get \(J_r=B^{(r)}(t)+O(1/s)\). Replacing \(t+q\) by \(w+q\) has relative error \(O(v/t)\) and \((t+q)^j B^{(j)}(t)=O(1)\). Consequently \[
 K_r=B^{(r)}(v)+O(v/t+t^d/s).
\] The error is smaller than every inverse power of \(v\). Since \(B'(Lv)\ge (Lv)^{-2}\) eventually, (2.3) holds at \(x=v\) with \(n=d\). Lemma 2.4 supplies the remaining \(d-1\) classes. \(\square\)

\subsection{Aligning the arguments and the exponential inputs}\label{aligning-the-arguments-and-the-exponential-inputs}

\emph{Proof of Theorem 2.1.} We may assume \(c(p)>0\). Clear the denominators at the common zero. For a shift write \(s=\chi(\mu)\) and introduce \(y\) by \[
 B(y)-B(s)=\upsilon(\nu).
 \tag{2.5}
\] Use ordinary graph equations for \(s\) and the other required arguments. The \(y\)-derivative in (2.5) is positive. Add variables for the infinite magnitudes and reciprocal magnitudes counted by \(c(p)\), using the appropriate sign at the given point and, for a reciprocal, a nonzero coefficient. All these additions preserve the difference between the number of variables and the row rank. Every occurrence of \(B\) of order zero is now in a difference (2.5). Its two arguments are either both finite or both infinite, since \(s\le y\le E(s)\). In the infinite case the two points are \(E\)-equivalent, since their \(B\)-difference lies in \([0,1]\). Changing either argument by a fixed number of iterates of \(L\) preserves its \(E\)-class. At finite arguments all the functions of \(B\) used here are restricted analytic on suitable standard compact intervals.

List the infinite evaluation points and the added infinite magnitudes as \(u_\ell\). Let \(c_E\ge c(p)\) be the number of their \(E\)-classes. Refine the equivalence relation by declaring two points equivalent when \(L^b u-L^c v\) is finite for some standard \(b,c\ge0\). This implies \(E\)-equivalence by Lemma 2.3 and the Abel equation. A finite difference remains finite under further common applications of \(L\), which proves transitivity. In each of the \(m\) finer classes take one representative and apply enough logarithms to it to align all comparisons simultaneously. More explicitly, take the maximum of the depths on the representative side and increase both depths in each comparison by the same amount to reach that maximum. We obtain centers \(A_i\) and depths \(b_\ell\) with \[
 L^{b_\ell}u_\ell=A_{i(\ell)}+\eta_\ell,\qquad \eta_\ell\in\mathcal O.
\] Introduce the intermediate logarithms as graph variables by \(e^v-q=u\), with \(\eta_\ell\) written as a difference. Each center is one of the resulting arguments, possibly at depth zero.

The centers meet the separation hypothesis below by construction. It is the logarithmic separation of \cite[§5]{CKP} expressed with \(L\), since \(L^j x-\log^{\circ j}x\) is infinitesimal at positive infinite \(x\) for every fixed \(j\) \cite[Fact 4.2]{CKP}. We also need independence of the \(W\)-classes.

\textbf{Lemma 2.6 (separation of logarithmic scales).} Let \(A_1,\ldots,A_m\) be positive infinite elements such that \(L^b A_i-L^c A_{i'}\notin\mathcal O\) for distinct indices \(i,i'\) and all standard \(b,c\ge0\). Put \(t_{ij}=L^j A_i\). Then the following family is independent over \(\mathbb Q\), \[
 [t_{ij}]\quad(1\le i\le m,\ j\ge1),\qquad [W(A_i)]\quad(1\le i\le m).
 \tag{2.6}
\]

\emph{Proof.} For distinct pairs of indices the ratio of the two \(t\)'s is infinite or infinitesimal. Otherwise one further \(L\) would give a finite difference, impossible for different centers and also for different depths of the same center. In a putative finite relation expand \[
 W(A_i)=\sum_{j=1}^K t_{ij}+W(t_{iK}),\qquad W(t_{iK})\sim t_{i,K+1},
\] taking \(K\) larger than every explicit depth. The remaining terms have pairwise separated magnitudes after collecting identical \(t\)'s. A largest nonzero term cannot give a finite sum. The remainders force all the \(W\) coefficients to vanish, and the other coefficients then vanish as well. \(\square\)

\textbf{Choice of exponential inputs.} Let \(\mathcal T\) be the span of (2.6). List all exponential inputs so far, including those of the graph rows. From them select \(g_1,\ldots,g_{h_0}\) whose cosets modulo \(\mathcal T\) form a basis for the image of their span there. In expressing every input class in this basis plus (2.6), only finitely many depths occur. Choose a standard \(M\ge1\) covering them all. Adjoin just the center logarithms by \[
 e^{t_{ij}}-q=t_{i,j-1}\quad(1\le j\le M),\qquad z_i=t_{iM}.
\] Append these \(mM\) inputs \(t_{ij}\) to the selected list, obtaining \(g_1,\ldots,g_h\). Replacing \(W(A_i)\) by \(W(z_i)=W(A_i)-\sum_{j=1}^M t_{ij}\) is an invertible basis change. Hence \[
 [g_b]\ (1\le b\le h),\qquad [W(z_i)],\quad [L^jz_i]\ (1\le i\le m,\ j\ge1)
 \tag{2.7}
\] are jointly independent. For each exponential input \(g\), including the new ones, there are standard rational coefficients such that \[
 g-\sum_b\alpha_{gb}g_b-\sum_i\gamma_{gi}W(z_i)\in\mathcal O.
 \tag{2.8}
\]

No further unrestricted exponentials are needed. With \(i=i(\ell)\) put \[
 \eta_{\ell,0}=\eta_\ell,\qquad
 \eta_{\ell,j+1}=\log\left(1+\frac{\eta_{\ell,j}}{t_{ij}+q}\right)
 \quad(0\le j<M).
\] These are globally subanalytic expressions locally, since the logarithm may be restricted to \([1/2,3/2]\). On the logarithm graphs, \(L^{b_\ell+j}u_\ell=t_{ij}+\eta_{\ell,j}\). Put \(v_\ell=\eta_{\ell,M}\). In (2.5) use \[
 B(u_\ell)=b_\ell+M+B(z_i+v_\ell).
\] For positive derivatives use the first equation of (2.1) successively down to \(z_i+v_\ell\). The intermediate arguments are available from the graph variables and the displayed recursion. Keep the logarithm graphs unchanged at this step. By the first rank observation, in the resulting \(n\) variables we still have \(n-k\) independent rows, say \(F_0\) at \(p_0\).

\subsection{Interpolation and a lift of the differential}\label{interpolation-and-a-lift-of-the-differential}

The uniform Hermite estimate of \cite[Proposition 5.2]{CKP} already allows coincident nodes. Here we need only a pointwise estimate with a constant independent of the node spacings. We give a direct proof using Rolle's theorem.

\textbf{Lemma 2.7 (Hermite coefficients).} Let \(z_i\) be positive infinite and let the offsets \(v_\ell\) assigned to it form a finite list in \(\mathcal O\), possibly empty. Fix a standard integer \(r_0\ge0\) (in the application, the largest required derivative order, or zero if none is required). At center \(i\) take the distinct \textbf{values} among \(0\) and the \(v_\ell\) assigned to it. Give each node multiplicity \(r_0+2\), for total multiplicity \(d_i+1\). Even a center with no evaluation has the node \(0\), so \(d_i\ge1\). Let \[
 P_i(v)=B(z_i)+P_i^+(v),\qquad
 P_i^+(v)=\sum_{r=1}^{d_i} a_{ir}\frac{v^r}{r!}
\] be the Hermite interpolant of \(v\mapsto B(z_i+v)\) through order \(r_0+1\) at those nodes. In particular \(a_{i1}=B'(z_i)\). The coefficients satisfy \[
 a_{ir}=B^{(r)}(z_i)+O(z_i^{-d_i-1})\qquad(1\le r\le d_i).
 \tag{2.9}
\]

\emph{Proof.} On a fixed standard compact interval containing the nodes in its interior the error has \(d_i+1\) zeros counted with multiplicities. By Rolle's theorem every derivative through order \(d_i\) vanishes somewhere on the interval. The derivative of order \(d_i+1\) is uniformly \(O(z_i^{-d_i-1})\) by Lemma 2.3. Repeated use of the mean value theorem down to order one gives (2.9) at zero, independently of the node spacings. \(\square\)

Choose one reference center \(i_*\) for each \(E\)-class. Write \(d_{\mathrm{tot}}=\sum_i d_i\). Enlarge \(p_0\) to \(\xi\) with the following \textbf{free} coordinates, listed with their values at \(\xi\), \[
 a_{ir},\qquad \omega_i=W(z_i),\qquad
 \beta_i=B(z_i)-B(z_{i_*})\quad(i\ne i_*),\qquad Y_b=e^{g_b}.
\] Set \(\beta_{i_*}=0\) as a constant. Their total number is \(d_{\mathrm{tot}}+2m-c_E+h\). No equations defining these values are imposed. In each difference use \(\beta_i+P_i^+(v)\) for \(B(z_i+v)\), and for positive orders use \((P_i^+)^{(r)}(v)\). Both sides of each difference have the same reference. Replace every \(e^g\), including those in the graph rows, by \[
 \mathcal E_g=\exp(R_g)\prod_b Y_b^{\alpha_{gb}}\prod_i a_{i1}^{-\gamma_{gi}},
 \qquad R_g=g-\sum_b\alpha_{gb}g_b-\sum_i\gamma_{gi}\omega_i.
 \tag{2.10}
\] Here the exponential of \(R_g\) can be restricted to a standard compact interval with the value in its interior by (2.8). The powers have positive bases. Thus the new rows \(\widetilde F\) are standard globally subanalytic \(C^1\) functions on an open domain containing \(\xi\) in the ultrapower. They vanish there by construction.

\textbf{Lemma 2.8 (lift of variations).} Suppose the rows \(F_0\) use Abel values only in differences with a common reference, positive derivatives through order \(r_0\) at the nodes of Lemma 2.7, and exponentials with decompositions (2.8). Replace each Abel value by \(\beta_i+P_i^+(v)\), each positive derivative by the corresponding derivative of \(P_i^+\), and each exponential by (2.10). With the free coordinates at the values specified above, the resulting system admits a linear lift \(\mathcal J\) with \(D\widetilde F(\xi)\mathcal J=DF_0(p_0)\). In particular, if the \(n-k\) rows of \(DF_0(p_0)\) are independent, the new differential has rank \(n-k\). Explicitly, \(\mathcal J\) extends any variation of the original \(n\) variables by \[
\begin{aligned}
 \dot a_{ir}&=a_{i,r+1}\dot z_i\quad(a_{i,d_i+1}=0),&
 \dot \omega_i&=-\dot a_{i1}/a_{i1},\\
 \dot\beta_i&=a_{i1}\dot z_i-a_{i_*1}\dot z_{i_*},&
 \dot Y_b&=Y_b\dot g_b .
\end{aligned}
\]

\emph{Proof.} The variation of \(P_i^+(v)\) is \((P_i^+)'(v)(\dot z_i+\dot v)-a_{i1}\dot z_i\). Adding \(\dot\beta_i\) gives the exact variation of \(B(z_i+v)\) less the variation at the reference, which cancels in the difference. For \(1\le r\le r_0\) the variation of \((P_i^+)^{(r)}(v)\) equals \[
 (P_i^+)^{(r+1)}(v)(\dot z_i+\dot v)=B^{(r+1)}(z_i+v)(\dot z_i+\dot v).
\] This is why one extra derivative was interpolated. Two expressions with equal node value still use their own variations. Finally, \[
 \frac{\dot{\mathcal E}_g}{\mathcal E_g}
 =\dot R_g+\sum_b\alpha_{gb}\frac{\dot Y_b}{Y_b}
       -\sum_i\gamma_{gi}\frac{\dot a_{i1}}{a_{i1}}=\dot g.
\] The finite residual must be retained as a function, since its differential need not be small. The calculation includes \(d_i=1\), when \(\dot a_{i1}=\dot \omega_i=0\) and \(r_0=0\). We have constructed the lift \(D\widetilde F(\xi)\mathcal J=DF_0(p_0)\) for arbitrary variations after the graph rewrites. Hence any row relation for \(D\widetilde F(\xi)\) is a row relation for \(DF_0(p_0)\), proving the rank assertion. \(\square\)

\subsection{The count}\label{the-count}

\emph{Conclusion of the proof of Theorem 2.1.} Lemma 2.2 gives \(\Delta(\xi)\le k+d_{\mathrm{tot}}+2m-c_E+h\). On the other hand \(\lambda(Y_b)=[g_b]\), and Lemma 2.5 applied at \(s=z_i\) using (2.9) supplies the \(d_i+2\) classes in (2.4) for each center. They are all independent together by (2.7). Thus \[
 h+d_{\mathrm{tot}}+2m\le\Delta(\xi)\le k+d_{\mathrm{tot}}+2m-c_E+h.
\] It follows that \(c(p)\le c_E\le k\). \(\square\)

The saving of one coordinate per \(E\)-class comes from the subtraction of a common reference in (2.5). Naming a free value of \(B\) at every center would remove precisely this saving.

\section{O-minimality, growth and speed}\label{o-minimality-growth-and-speed}

\textbf{Smooth family criterion} \cite[§7.1, Theorem 7.3]{CKP}. A family of total smooth functions is geometric if in each arity it is an algebra containing the real polynomials, admits reciprocals of nowhere-zero members and is stable under affine pullback between arbitrary positive arities. It is \(0\)-regular if for every square map \(F\) of members and every target \(a\), the fiber \(F^{-1}(a)\) contains only finitely many points with invertible derivative. Equivalently one can test the zero fiber alone, since \(F-a\) also has components in the family. A geometric family closed under partial differentiation and \(0\)-regular generates an o-minimal expansion of the real field.

\textbf{Upper approximation theorem} \cite{BS}. Suppose \(S\) is a closed o-minimal W-structure determined by its smooth functions. Let \(Z\subseteq\mathbb R^d\) be a nonempty closed member of the Charbonnel closure \(\operatorname{Ch}(S)\), and suppose \(Z\) has empty interior. By \cite[Definitions 6.3--6.6 and Theorem 6.11]{BS}, there are \(\ell\ge1\) and finitely many maps \[
 F_j:\mathbb R^{d+\ell-1}\to\mathbb R^\ell
\] with components in \(M_{d+\ell-1}(S)\) such that, for all sufficiently small positive \(\eta,\varepsilon_1,\ldots,\varepsilon_\ell\) chosen successively in this order, every \(a\in Z\) with \(\|a\|\le1/\eta\) admits \(b\in\mathbb R^d\), \(u\in\mathbb R^{\ell-1}\) and \(j\) with \[
 \|a-b\|<\eta,\qquad F_j(b,u)=\varepsilon.
\] To see this specialization, use only the upper approximation of \(\partial Z=Z\) on bounded sets \cite[Definition 6.4(2)]{BS}. Fixing any point of \(Z\) and taking \(\eta\) small enough to include it in the ball shows that the approximating union cannot be empty. Each constituent in \cite[Definition 6.6]{BS} has \(\ell-1\) auxiliary variables, so \(\ell\ge1\), and the same \(\ell\) works for the whole union. The thresholds for the perturbations may depend on \(\eta\) and the preceding perturbations \cite[Definition 6.3]{BS}. The maps are fixed before any of these choices.

\textbf{Theorem 3.1 (finite Abel shifts).} Under the hypotheses of §2, for arbitrary real \(q\), the structure \[
 \mathcal U_B=(\mathbb R_{\mathrm{an},\exp},\Phi_B|_{[x_0,\infty)\times[0,1]})
\] is o-minimal and exponentially bounded. In fact \(c(p)\le\dim A\) for every nonempty definable set \(A\) and every \(p\in{}^*A\).

\emph{Proof.} We first verify the hypotheses of the smooth family criterion. See also \cite[Definitions 1.1--1.4 and the theorem on p. 1]{Am}. The family \(\mathcal G\) of §2.1 consists of total smooth functions. At either endpoint of the time interval the inverse function theorem gives a local analytic extension of \(\Phi_B\). The rings contain all polynomials, allow all affine pullbacks and are closed under reciprocals of nowhere-zero members. Partial differentiation preserves the family. Indeed \(\varphi'(t)=(1+t^2)^{-3/2}\), the derivatives of a function analytic near the cube are analytic there, and \[
 \partial_x\Phi_B(x,u)=\frac{B'(x)}{B'(\Phi_B(x,u))},\qquad
 \partial_u\Phi_B(x,u)=\frac1{B'(\Phi_B(x,u))}.
\] All denominators here are positive after the parametrizations of §2.1. The remaining assertions follow by the chain and quotient rules.

The expansion of the real field by \(\mathcal G\) is interdefinable with \(\mathcal U_B\). The range of \(\varphi\) is \((-1,1)\) and closure of graphs recovers analytic values on the closed cube. The other parametrizations cover \([x_0+1,\infty)\times[0,1)\). Use \(\Phi_B(x,1)=E(x)\) for the missing endpoint and restricted analyticity after rescaling for the compact strip. Conversely \(B'(x)=1/\partial_u^+\Phi_B(x,0)\) and all higher derivatives are obtained by definable limits on the open ray. Endpoint values are available by continuity.

\textbf{Finiteness of regular fibers.} First fix a system as in Theorem 2.1 and select \(k+1\) coordinate magnitudes or reciprocal magnitudes, in order, writing them as \(z_1,\ldots,z_{k+1}\). There is an integer \(M\) above the start of the tail such that no real regular zero has all the selected quantities defined and \[
 z_1>M,\qquad z_{i+1}>E^{\circ M}(z_i)\quad(1\le i\le k).
 \tag{3.1}
\] Otherwise a sequence of such zeros with \(M\to\infty\) would represent a regular zero with at least \(k+1\) distinct classes, contrary to Theorem 2.1. The same \(M\) works for finitely many systems and selections, by taking a maximum. This is the only use of the counting estimate in the argument.

Apply this with \(k=0\). The regular zeros of any fixed square system are bounded, and the same holds after translating any one coordinate by any real constant (in particular by the corresponding \(a_i\) below), since the family is stable under affine substitution. If infinitely many distinct regular zeros existed, some sequence of them would converge to a point \(a\). Along a subsequence, some \(x_i-a_i\) would be nonzero and tend to zero, contradicting (3.1) for its reciprocal magnitude in the translated system. Applying this to all constant translates of the equations gives \(0\)-regularity. Now the smooth family criterion gives o-minimality. The criterion is independent of the Abel parameter, so the proof is uniform in \(q\).

\textbf{Passing to definable sets.} Write \(\mathcal R_{\mathcal G}\) for the real field expanded by \(\mathcal G\). To apply the upper approximation theorem we verify its hypotheses and identify the class of sets to which it applies. Put \[
 S_n=\{f^{-1}(0):f\in\mathcal G_n\},\qquad S=(S_n)_{n\ge1}.
\] This is a closed o-minimal W-structure \cite[Definitions 4.1--4.2]{BS}. Finite systems of polynomial equations are represented by sums of squares, so \(S\) contains all real algebraic sets. Affine pullbacks include coordinate permutations. The equation \(f^2+g^2=0\) gives intersections, and pulling back to disjoint coordinate blocks first gives Cartesian products. Every zero set is closed by continuity. For each fixed member of \(S_n\), its intersections with affine subspaces form a definable family in the o-minimal structure \(\mathcal R_{\mathcal G}\). The numbers of connected components are therefore uniformly bounded, as required.

For each \(A\in S_n\) choose \(f_A\in\mathcal G_n\) with zero set \(A\). Its graph belongs to \(S_{n+1}\) by the equation \(y-f_A(x)=0\). This verifies determination by smooth functions \cite[Definition 6.1]{BS} with no auxiliary variables. With these choices, \(M_n(S)\subseteq\mathcal G_n\) by \cite[Definition 6.5]{BS}, since \(\mathcal G_n\) is a differential ring containing the chosen functions, all polynomials and the required reciprocals of positive polynomials.

Now \(\operatorname{Ch}(S)\) contains \(S\) and is closed under finite unions and coordinate projections by \cite[Definition 4.4]{BS}. It is itself a W-structure by \cite[Theorem 4.11]{BS}, giving intersections, products and coordinate permutations. Closure under complements follows from \cite[Theorem 7.11]{BS}. Thus \(\operatorname{Ch}(S)\) contains every \(\mathcal R_{\mathcal G}\)-definable set. Indeed, \(S\) already contains the graphs of all members of \(\mathcal G\) and all real algebraic sets, including singletons for parameters, and the order relation is obtained by projecting \(y-x=t^2\) with \(t\ne0\).

\textbf{Application of the upper approximation theorem.} Let \(Z\subseteq\mathbb R^d\) be nonempty, closed, \(\mathcal R_{\mathcal G}\)-definable and of empty interior. By the preceding verification, the upper approximation theorem gives maps \(F_j\) with components in \(\mathcal G_{d+\ell-1}\). Treat \(\varepsilon\) as a variable block alongside \(b\) and \(u\). The Jacobian of \(F_j(b,u)-\varepsilon\) is \([\,D_bF_j\ \ D_uF_j\ \ {-I_\ell}\,]\), so every zero is regular in these variables, even if \(F_j\) has a singular fiber at the chosen value. Thus \[
 N=d+(\ell-1)+\ell,\qquad k=N-\ell=d+\ell-1.
\] We apply (3.1) to the \(k+1\) quantities \[
 |b_1|,\ldots,|b_d|,\quad 1/|\varepsilon_1|,\ldots,1/|\varepsilon_\ell|.
\] Take a common \(M\) for the finitely many maps before choosing any perturbations. We claim that no \(a\in Z\) satisfies \[
 a_1>M+1,\qquad a_{i+1}>1+E^{\circ M}(a_i+1)\quad(1\le i<d).
 \tag{3.2}
\] For such an \(a\), first take \(\eta<1\) small enough to include \(a\) in the ball and meet the first threshold. Next choose the parameters successively below their thresholds, with \[
 1/\varepsilon_1>E^{\circ M}(a_d+1),\qquad
 1/\varepsilon_{i+1}>E^{\circ M}(1/\varepsilon_i).
\] The upper approximation theorem supplies \(j,b,u\) for this tuple of perturbations. Since \(|b_i-a_i|<\eta<1\), we have \(b_1>M\) and \(b_{i+1}>E^{\circ M}(b_i)\) for \(i<d\). Also \(1/\varepsilon_1>E^{\circ M}(b_d)\). Together with the remaining reciprocal inequalities this gives the forbidden configuration (3.1) at a regular zero. The tolerance \(\eta\) controls the ball and the approximation error only, so it contributes no variable to \(N\).

For a definable unary \(h\) apply (3.2) to the closure of the graph of \(|h|\), which has empty interior by o-minimal dimension theory. This gives \(|h(t)|\le1+E^{\circ M}(t+1)\) eventually. This bound is dominated by a fixed iterate of \(\exp\) since \(E(x)\le \exp^{\circ2}(x)\) and \(x+1\le\exp x\) eventually.

Finally, if \(p\in{}^*A\) has more than \(r=\dim A\) classes, select \(r+1\) infinite representatives in increasing order, omitting the zero denominators from the domain of the selection. The closure of the resulting image of \(A\) in \(\mathbb R^{r+1}\) is definable of dimension at most \(r\). The selected tuple satisfies (3.2) in the ultrapower for every standard sufficiently large \(M\), since \(1+E^{\circ M}(t+1)\le E^{\circ(M+2)}(t)\) on the tail. This contradicts the bound just proved. \(\square\)

\textbf{Corollary 3.2 (unit speed).} Let \(h\) be \(\mathcal U_B\)-definable, eventually strictly increasing to infinity. Then \(h(E(x))/h(x)\to\infty\). In external coordinates, \[
 \Lambda_h(s)=B(h(B^{-1}(s)))=s+c_h+\varepsilon_h(s),\qquad
 \varepsilon_h(s)\longrightarrow0.
\] Either \(\varepsilon_h'\) vanishes eventually or \(\varepsilon_h'(s+1)/\varepsilon_h'(s)\to0\).

\emph{Proof.} The ratio has an extended limit by o-minimality. A finite limit would give \(h(E^{\circ j}(x))=O_j(h(x))\) for every fixed \(j\), so \(h^{-1}(h(x)^2)\) would exceed every fixed iterate of \(E\). This contradicts Theorem 3.1, since \(E^{\circ2}>\exp\) eventually.

Apply the exponential bounds to both \(h\) and its eventual inverse. For some fixed \(j\), \(h(x)\le E^{\circ j}(x)\) and \(x\le E^{\circ j}(h(x))\) eventually. Thus \(|\Lambda_h(s)-s|\le j\). On a \(C^1\) tail the function \[
 D_h(x)=\Lambda_h'(B(x))=h'(x)B'(h(x))/B'(x)
\] is definable. Thus \(\Lambda_h'\) is eventually monotone with an extended limit, necessarily \(1\) by the displacement bound. Consequently the displacement is eventually monotone as well and converges to a finite \(c_h\).

If \(e=\Lambda_h'-1\) does not vanish eventually, it has fixed nonzero sign and \(|e|\) decreases to zero. Apply the first assertion to the definable function \(H_0=1/|D_h-1|\), which tends to infinity and is eventually strictly increasing by o-minimality. Then \(|e(s+1)/e(s)|=H_0(x)/H_0(E(x))\to0\) for \(s=B(x)\). \(\square\)

\section{Iteration samples with arbitrary relations}\label{iteration-samples-with-arbitrary-relations}

The qualitative d-minimality conclusion has precedents that apply here. The iterates of \(\sigma\) are cofinal among definable unary germs by exponential boundedness and \(\sigma^{\circ2}>\exp\) eventually. Thus \cite{MT} applies to the iteration sequence. In particular each base-definable image \(F(\Omega^d)\) is a finite union of discrete sets, since it is countable and has empty interior. The sparse-set theorem \cite{FS} transfers this qualitative control to expansions naming arbitrary relations on the sequence. For fast sequences the corresponding preservation theorem is \cite{FM}. We give a direct proof with the sharp image bound (4.1) and trace its effect through real quantifiers.

\textbf{Theorem 4.1.} Let \(\mathcal S\) be an exponentially bounded o-minimal expansion of the real exponential field. Let \(\sigma\) be definable and increasing on an invariant right ray, with \(\sigma^{\circ2}(t)>\exp t\) eventually. Let \(\Omega=\{w_i:i\ge0\}\) with \(w_{i+1}=\sigma(w_i)\) and \(w_i\) strictly increasing to infinity. Then for any \(\mathcal S\)-definable \(F:\mathbb R^d\to\mathbb R\), \[
 \big(\overline{F(\Omega^d)}\big)^{(d+1)}=\varnothing,
 \tag{4.1}
\] where the superscript denotes repeated passage to accumulation points. For every \(d\ge1\) and every such \(\Omega\), the bound \(d+1\) is optimal, as witnessed by \(F(x)=\sum_{j=1}^d(1+x_j^2)^{-1}\). In particular \(\Omega\) is sparse. In the expansion by all subsets of all finite powers of \(\Omega\), for every definable family of unary sets \(D_a\) there is a finite \(r\) independent of \(a\) with \((\partial D_a)^{(r)}=\varnothing\). Consequently the expansion is d-minimal, meaning that each such fiber is the union of an open set and uniformly finitely many discrete sets.

\emph{Proof.} We can discard a finite prefix, fixing any discarded arguments as parameters and taking finite unions. We assume \(w_0>1\) and \(\sigma^{\circ2}>\exp\) on \([w_0,\infty)\). Extend \(\sigma\) definably off this ray whenever a total function is needed.

\textbf{A uniform iterate bound.} For a total definable \(F(u,t)\) there is one integer \(j\) and a definable threshold \(T(u)\) such that \[
 |F(u,t)|\le\sigma^{\circ j}(t)\qquad(t>T(u)).
 \tag{4.2}
\] By cell decomposition in the last variable, partition the parameter space into cells \(C\) so that on each, above a continuous definable graph \(a(u)\) (take a constant if the top cell has no lower endpoint), the function is continuous. The cells are locally closed. For \(t>1\) take \[
 C_t=\{u\in C:\|u\|\le t,\;
  \operatorname{dist}(u,\overline C\setminus C)\ge 1/t,\; a(u)\le t-1\},
\] dropping the distance condition for an empty frontier. These sets are compact and increasing, and exhaust \(C\). The maximum of \(|F(u,t)|\) on \(C_t\), set to zero if empty, is a definable unary function of \(t\). Exponential boundedness and the comparison with \(\sigma^{\circ2}\) give one iterate for all the finitely many cells. Membership in \(C_t\) for all sufficiently large \(t\) gives the required definable threshold.

For each total definable \(F\) of arity \(d\ge1\) there is consequently an integer \(N\) such that \[
 |F(w_{i_1},\ldots,w_{i_d})|\le w_{i_d+N}
 \qquad (i_1\le\cdots\le i_d).
 \tag{4.3}
\] The unary case follows by enlarging the bound at finitely many indices. Induct on arity. Apply the induction hypothesis to \(T\) on the prefix. If \(i_d-i_{d-1}>N_T\), use (4.2). For each remaining gap \(g\) substitute \(\sigma^{\circ g}\) of the penultimate argument for the last argument and apply induction again. Finitely many permutations cover arbitrary tuples.

\textbf{Compactifying the gaps.} First make \(F\) bounded by composing with the homeomorphism \(\varphi:\mathbb R\to(-1,1)\) of §2.1. On sorted tuples use the gap coordinates \(h_1=i_1\), \(h_j=i_j-i_{j-1}\) for \(j>1\). The sampled function extends continuously to \[
 D_d=(\mathbb N_0\cup\{\infty\})^d
\] with the one-point compactification in each factor. To see this, induct from \(d=0\). At a boundary point let \(m\) be the last coordinate equal to infinity. Along any sequence of finite gap tuples approaching it, all later gaps are eventually fixed. Collapse their arguments by fixed iterates of \(\sigma\) into a bounded definable function \(G(u,t)\) of the first \(m\) arguments. Here \(t=w_{i_m}\). The bounded definable function \(F_\infty(u)=\lim_{t\to\infty}G(u,t)\) exists by o-minimality. For any \(\epsilon>0\) take a definable threshold for \(|G(u,t)-F_\infty(u)|<\epsilon\). Estimate (4.3) on the prefix makes this inequality hold uniformly once \(h_m\) exceeds a fixed bound depending on \(\epsilon\) and the fixed later gaps. For \(m=1\) this is ordinary convergence. The samples of \(F_\infty\) on the earlier gaps have a unique limit by induction. Thus the graph closure has a single point in every fiber over \(D_d\), and compactness gives continuity.

The \(r\)-th derived set of \(D_d\) consists of points with at least \(r\) infinite coordinates, by induction. For a continuous map on a compact metric space, each accumulation point of the image comes from an accumulation point of the domain, by taking a convergent subsequence of preimages of distinct values. Iterating, the image has empty \((d+1)\)-st derived set. This image is the closure of the sorted samples. Finite unions preserve the bound. Restriction to \((-1,1)\) and application of \(\varphi^{-1}\) give (4.1) for the original function. A closed set of finite derived length contains no interval.

\textbf{Sharpness.} For the displayed example let \(K=\overline{F(\Omega^d)}\) and \(c_i=(1+w_i^2)^{-1}\). On a positive tail the \(c_i\) are distinct and decrease to zero. For \(0\le r\le d\), every sum of \(d-r\) such terms belongs to \(K^{(r)}\), with \(K^{(0)}=K\). This holds by definition for \(r=0\). Given a sum \(s\) of \(d-r-1\) terms, the distinct points \(s+c_i\in K^{(r)}\) tend to \(s\), proving the induction step. The empty sum gives \(0\in K^{(d)}\).

\textbf{Projection and boundaries.} We give the argument to account for quantifiers over the whole real line. Consider sets of tuples \(x\) whose membership is determined by the truth values of finitely many types of base-definable tests \(X_j(u,x)\) at all \(u\in\Omega^{m_j}\). Allow any fixed Boolean rule on this entire indexed array. Such sets include the atomic conditions of the expansion, using equality of a tuple of terms with a sample tuple for an added relation. They are closed under Boolean operations.

To project out \(t\) from \((x,t)\), decompose the tests in the variable \(t\). They are determined by finitely many base parameter tests and the signs of \(t-f_i(u,x)\) for a finite list of definable endpoint functions, extended by zero outside their domains. It suffices to determine which complete indexed sign assignments can occur. If any equality is prescribed, pairwise comparisons suffice. Otherwise let \(\mathcal A^-\) be the lower endpoints and \(\mathcal A^+\) the upper endpoints of the prescribed strict inequalities. For nonempty \(\mathcal A^-,\mathcal A^+\), first require \(a<b\) for all \(a\in \mathcal A^-,b\in \mathcal A^+\). A real point strictly above \(\mathcal A^-\) and below \(\mathcal A^+\) exists precisely when at least one of the following holds.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\mathcal A^-\) has no maximum \textbf{and} \(\mathcal A^+\) has no minimum.
\item
  Some \(a\in \mathcal A^-,b\in \mathcal A^+\) satisfy \(b-a<2(b'-a')\) for every \(a'\in \mathcal A^-,b'\in \mathcal A^+\).
\end{enumerate}

Indeed the second condition expresses a positive gap between the supremum and infimum. At a shared cut both extrema must be absent. If just \(\mathcal A^-\) is nonempty it suffices that some \(a\in \mathcal A^-\) satisfy \(a'<a+1\) for all \(a'\in \mathcal A^-\), and the other one-sided case is symmetric. With no constraints every point works. All these checks use only finitely many types of base comparisons involving at most four sample tuples at a time. The choices of assignments and all checks on their indices are part of the Boolean rule. This proves closure under projection.

Now fix the parameters \(p\) of a unary family. Off the union of the closures of its endpoint images \(f_i(\Omega^{m_i},p)\) every test is locally constant in the unary variable on a common interval. The boundary of the fiber therefore has empty \(r\)-th derived set for \(r=1+\max_i m_i\) by (4.1), allowing constant endpoints. An empty endpoint list gives empty boundary. Each fiber is its interior together with the intersections of the fiber with successive differences of the derived sets of its boundary. These are discrete, with a uniform finite bound on their number. For fixed \(r\) these boundary and derivative operations are first-order, so the bound also holds in elementary extensions. This proves d-minimality. \(\square\)

\textbf{Remark 4.2 (fast samples).} In the fast-sequence case of \cite{FM} the same endpoint argument works without a definable successor. Suppose \(\mathcal S\) is an o-minimal expansion of the real field and \(w_i\) increases to infinity with \(H(w_i)<w_{i+1}\) eventually for each definable unary \(H\). After sorting and identifying repeated indices, restrict to strictly increasing tuples. For each total definable \(F\) of \(d\) variables, \[
 |F(w_{i_1},\ldots,w_{i_d})|<w_{i_d+1}
\] uniformly once \(i_d\) is large enough. Indeed the compact exhaustion in the proof of (4.2) gives \(|F(u,t)|\le H(t)\) above a definable threshold \(T(u)\) for some definable unary \(H\). Induct on arity, starting with fast growth for unary functions. The threshold on the prefix is smaller than \(w_{i_{d-1}+1}\le w_{i_d}\) for large penultimate index. Finitely many exceptional prefixes are handled by increasing the cutoff on the last index. Apply fast growth to \(H\).

For bounded \(F\), apply this threshold argument to convergence to \(F_\infty(u)=\lim_{t\to\infty}F(u,t)\). As the last index tends to infinity, the error tends to zero uniformly on strictly increasing tuples. Every accumulation point of the sampled image therefore lies in the closure of the sampled image of \(F_\infty\), since bounded last index gives only finitely many tuples. Starting at arity zero, this proves (4.1) by induction. Undo the bounded transformation and use the projection argument of Theorem 4.1. This proves the bound and recovers the d-minimality conclusion of \cite{FM}.

\section{The standard orbit and the two-group question}\label{the-standard-orbit-and-the-two-group-question}

This section uses the finite-shift theorem proved in §§2--3 and the orbit estimate of §4. Fix a single analytic coordinate \(B\) for \(E_q\) with \(B'>0\) on a tail, as in §2. By §1 such a coordinate exists for every real \(q\). In particular \(q=0\) is realized by Kneser's Abel function \cite{Kn} (see also \cite[Example 1.5]{CKP}).

\subsection{Standard interpolation and growth}\label{standard-interpolation-and-growth}

Choose an integer \(n_0\) large enough that \(w_k=X(n_0+k)\) starts on the tail in question. For a compact interval \(I_*\) in the original ray of strict increase and validity of the Abel equation, containing \([w_0,w_1]\) in its interior, take \[
 \Psi_B(w,x)=X(B(w)+B(x)-n_0),\qquad
 \mathcal S_B=(\mathbb R_{\mathrm{an},\exp},\Psi_B|_{[w_0,\infty)\times I_*}),
 \qquad \Omega_B=\{w_k:k\ge0\}.
\] Here \(X\) denotes the inverse on that original ray, so a small negative shift at \(w_0\) is allowed. This is the interpolant of \cite[§5]{G9}, since \(\Psi_B(w_k,x)=E_q^{\circ k}(x)\).

\textbf{Theorem 5.1.} The structure \(\mathcal S_B\) is o-minimal and exponentially bounded. Every \(\mathcal S_B\)-definable \(h\) eventually strictly increasing to infinity satisfies \[
 h(E_q(w))/h(w)\longrightarrow\infty,\qquad
 B(h(X(s)))=s+c_h+\varepsilon_h(s),\qquad \varepsilon_h(s)\to0,
\] with \(\varepsilon_h'\) eventually zero or \(\varepsilon_h'(s+1)/\varepsilon_h'(s)\to0\). The orbit \(\Omega_B\) is sparse in \(\mathcal S_B\), and adjoining all relations on its finite powers gives a d-minimal expansion.

\emph{Proof.} The analytic parameter map \(x\mapsto B(x)-n_0\) on \(I_*\) and its inverse on the image are restricted analytic after rescaling. Its range contains \([0,1]\). Thus \(\Psi_B\) defines \(\Phi_B\). Conversely, to realize any shift in that bounded range, apply a bounded number of integer steps, forward by \(E_q\) or backward by its inverse, and one step in \([0,1]\). This works uniformly for all sufficiently large \(w\) by a finite partition of the parameter interval. On the remaining compact rectangle use restricted analyticity. Thus \(\mathcal S_B\) and \(\mathcal U_B\) are interdefinable. Apply Theorem 3.1 and Corollary 3.2. Theorem 4.1 applies to \(\sigma=E_q\) since \(E_q^{\circ2}>\exp\) eventually. \(\square\)

For \(q\le1\) this answers the exponential boundedness question for the standard interpolant in \cite[§5]{G9} affirmatively. The theorem makes no assertion that a prescribed transition between two coordinates is definable in this structure.

The expansion obtained by adjoining only \(B'\) or any fixed collection of constant shifts to \(\mathbb R_{\mathrm{an},\exp}\) is a reduct of \(\mathcal S_B\) and hence exponentially bounded. This includes infinite collections, since each formula uses only finitely many shift symbols.

\subsection{Asymptotic integration and the Pfaffian closure}\label{asymptotic-integration-and-the-pfaffian-closure}

A structure is \emph{levelled} if each definable unary germ \(f\) tending to infinity has an integer level \(s\), meaning \(\log^{\circ(N+s)} f(x)\sim\log^{\circ N}x\) for some \(N\ge\max(0,-s)\) \cite{MM}. Here \(\sim\) denotes a ratio tending to one. Closure under \emph{asymptotic integration} means that each eventually nonzero definable unary \(g\) admits an eventually differentiable definable \(f\) with \(f'\sim g\).

\textbf{Corollary 5.2.} There exists an exponentially bounded o-minimal expansion of the real exponential field which is not levelled, is not closed under asymptotic integration and has a Pfaffian closure which is not exponentially bounded. Each \(\mathcal S_B\) above has all three properties.

\emph{Proof.} First, \(\Phi_B(\,\cdot\,,1/2)\) is an increasing compositional square root of \(E_q\) on a tail. In a levelled structure the level of a germ tending to infinity is an integer, additive under composition, and \(E_q\) has level one \cite[pp. 243, 245]{MM}. The square root would have twice its integer level equal to one.

Next, \(B'\) is definable by differentiating the shift with respect to \(u\) at zero and taking the reciprocal. If a definable \(f\) had \(f'\sim B'\), integration of the two-sided estimates \((1-\epsilon)B'<f'<(1+\epsilon)B'\) and divergence of \(B\) would give \(f\sim B\). Then \(f\) would increase to infinity with \(f(E_q(w))/f(w)\to1\), contradicting Theorem 5.1. In particular \(B\) itself is not definable. This is failure of asymptotic integration for an explicit positive definable function.

Finally the graph of \(B\) on an open tail is a Rolle leaf of \(dy-B'(x)\,dx=0\) in the corresponding open strip. Indeed the level sets of \(y-B(x)\) are connected maximal integral manifolds closed in the strip. Any \(C^1\) path joining two points of one such leaf has tangent in the kernel of the form at some interior time, by Rolle's theorem applied to this first integral along the path. The o-minimal Pfaffian closure \cite{Sp} therefore defines \(B\). It defines \[
 w\longmapsto B^{-1}(2B(w)),
\] which exceeds \(E_q^{\circ j}(w)\) eventually for each fixed \(j\) since \(2B(w)>B(w)+j\) eventually. This suffices because \(E_q^{\circ2}>\exp\) eventually. \(\square\)

\textbf{Comparison with growth results.} The last argument gives a direct witness to the conclusion of \cite[Corollary 2, p. 440]{MS}. That result assumes an o-minimal expansion defining the exponential and failure of asymptotic integration. Theorem 5.1 verifies exponential boundedness of the base as well. The half-shift and the closure obstruction are the mechanisms of \cite[Proposition 3.3]{G9}.

In particular, exponential boundedness alone does not pass from an o-minimal expansion of the real field to its Pfaffian closure. This conflicts with the unrestricted formulation in \cite[item (8), p. 9]{Ed}. A related assertion occurs in the report \cite[p. 1867]{S04}, where the preceding discussion also involves analytic cell decomposition. We have not established analytic cell decomposition for \(\mathcal S_B\). The analytic stratification statement in \cite[p. 215]{LS} concerns that extra hypothesis. The growth theorem \cite[Theorem 3]{LMS} starts with a \textbf{polynomially bounded} base, whereas \(\mathcal S_B\) defines \(\exp\). Neither of those theorems is contradicted here.

\subsection{An ordered group on the real line}\label{an-ordered-group-on-the-real-line}

The question in \cite[p. 1]{MSt} asks whether a definable ordered group on the line in an o-minimal expansion of the real exponential field must be definably isomorphic to ordinary addition. Walsberg \cite[Question 3.5]{Wa} gives the version for o-minimal expansions of the real field with additive and positive multiplicative targets and notes the sufficient condition of exponential boundedness of the Pfaffian closure. Over the real exponential field the two targets are definably isomorphic via \(\exp\). Onshuus \cite[p. 13]{On} discusses the possible need for additional isomorphisms for one-dimensional torsion-free groups.

Miller's proof in \cite[pp. 1--2]{Mi} gives a conditional route to a negative answer. If some o-minimal expansion of \((\mathbb Q,<,+)\) defines a function with bounded domain and unbounded image, his argument produces an o-minimal expansion of the real exponential field with an ordered group on the line that is not definably order-isomorphic to addition. This also rules out a definable group isomorphism to addition. Such a map would be continuous by o-minimality and translation (as in the proof of Theorem 5.3), hence strictly monotone, and composing with negation if necessary would give an order isomorphism. Theorem 5.3 requires no such hypothesis on the rationals.

We apply the construction of \cite[Proposition 3.1 and Corollary 3.4]{G9}. We give the coding explicitly because the structure in which the group is defined differs from the exponentially bounded base.

Write \(b(w)=B(w)-n_0\) on \([w_0,\infty)\) and put \[
 \mathrm{Eq}_b(w,x,y,z)\quad\Longleftrightarrow\quad
 b(w)-b(x)=b(y)-b(z)
\] on that ray, with the relation false elsewhere. Write \(\mathcal R_b=(\mathbb R_{\exp},\mathrm{Eq}_b)\) and let \(\mathcal S_B^\#\) be the d-minimal expansion in Theorem 5.1.

\textbf{Orbit coding lemma.} The structure \(\mathcal S_B^\#\) defines \(\mathrm{Eq}_b\), but \(\mathcal R_b\) does not define \(b\), even with parameters.

\emph{Proof.} Each \(w\ge w_0\) has a unique representation \[
 w=\Phi_B(w_i,u),\qquad w_i\in\Omega_B,\quad 0\le u<1.
\] The pair \((w_i,u)\) is definable in \(\mathcal S_B^\#\) as a function of \(w\), since the successive half-open intervals \([w_i,w_{i+1})\) partition the ray. Externally \(b(w)=i+u\). For four points with pairs \((w_i,u),(w_j,v),(w_k,r),(w_l,s)\), equality of differences amounts to \[
 i-j-k+l=-(u-v-r+s).
\] The left side is an integer and the right side belongs to \((-2,2)\). For each \(a=-1,0,1\) the relation \(i-j-k+l=a\) on the four \textbf{orbit points} is named in \(\mathcal S_B^\#\). Testing the fractional equality for each of these three values defines \(\mathrm{Eq}_b\) without converting the indices to field elements. If \(\mathcal R_b\) defined \(b\), then \(\mathcal S_B^\#\) would define \(b(\Omega_B)=\mathbb N_0\) and thus a countable dense set of rationals, impossible by d-minimality. Indeed a countable set has empty interior, while a finite union of discrete subsets of the line is nowhere dense. \(\square\)

\textbf{Theorem 5.3.} The expansion \(\mathcal R_b=(\mathbb R_{\exp},\mathrm{Eq}_b)\) is o-minimal. It defines, without parameters, a continuous ordered group operation on \(\mathbb R\) with no definable group isomorphism to \((\mathbb R,+)\), even with real parameters.

\emph{Proof.} The relation is definable in the o-minimal Pfaffian closure of \(\mathcal S_B\) by Corollary 5.2 and its proof. Hence \(\mathcal R_b\) is o-minimal.

Externally put \(\theta(t)=\operatorname{sgn}(t)b(w_0+|t|)\) and \(t\oplus u=\theta^{-1}(\theta(t)+\theta(u))\). The map \(\theta\) is an increasing homeomorphism of \(\mathbb R\) onto itself, so this is a continuous ordered group. Its graph is parameter-free in \(\mathcal R_b\) because \(w_0=\min\{w:\mathrm{Eq}_b(w,w,w,w)\}\). Indeed \(b(a)+b(c)=b(d)\) is \(\mathrm{Eq}_b(d,a,c,w_0)\). Separating the signs in \(\theta(t)+\theta(u)=\theta(v)\) reduces to this identity, to its permutations, or to the case where three nonnegative summands have sum zero.

Any definable group isomorphism \(f\) to addition would be continuous on an open interval by o-minimality, hence everywhere by translation in the two groups. The continuous additive map \(f\circ\theta^{-1}\) must then be \(t\mapsto ct\) for some \(c\ne0\). This would define \(b(w)=f(w-w_0)/c\) with real parameters, contradicting the orbit coding lemma. \(\square\)

The choice of the initial point in §1 is immaterial. To pass from the relation on \([w_0,\infty)\) to one on an earlier closed ray \([a,\infty)\) in the range of validity, choose \(m\) with \(E_q^{\circ m}(a)\ge w_0\) and apply this same iterate to all four arguments. Each difference is unchanged. Restriction gives the opposite definition. Reversing the role of the endpoints handles any later ray as well.

For each such \(a\) the same minimum formula recovers the endpoint from its relation. If \(f\) were a definable isomorphism for the group based at \(a\), the continuity argument would give \[
 f(w-a)=c(B(w)-B(a))\qquad(w\ge a)
\] for a real \(c\ne0\). This defines \(b\) on the common tail with parameters. For any missing initial segment choose a fixed \(m\) taking the entire segment into that tail and use \(b(w)=b(E_q^{\circ m}(w))-m\). The two difference structures are interdefinable with parameters, so this contradicts the orbit coding lemma and completes the main theorem.

\textbf{Orbit ratio lemma.} If \(f\) is \(\mathcal S_B^\#\)-definable on an orbit tail and \(f(w_i)\to+\infty\), then \(f(w_{i+1})/f(w_i)\) cannot tend to one. No monotonicity is required.

\emph{Proof.} Write \(a_i=f(w_i)\) and choose \(k\) with \(a_i>0\) for \(i\ge k\). The countable set \[
 Q=\{a_i/a_j:i,j\ge k\}
\] is definable by ranging over pairs in \((\Omega_B\cap[w_k,\infty))^2\). Suppose \(a_{i+1}/a_i\to1\). Fix \(t>1\). For each \(j\ge k\) let \(i>j\) be the first index with \(a_i\ge t a_j\). Such an index exists by divergence. Then \[
 t\le a_i/a_j<t\,a_i/a_{i-1}.
\] As \(j\to\infty\), the upper bound tends to \(t\). Thus \(\overline Q\) contains \([1,\infty)\) and, by reciprocation, all positive reals. This contradicts d-minimality, since a countable definable subset of the line is nowhere dense. The first crossing is used only in the limit argument. \(\square\)

\textbf{Corollary 5.4.} Both \(\mathcal R_b\) and the Pfaffian closure of \(\mathcal S_B\) define a transexponential function. For every \(\mathcal R_b\)-definable unary \(f\) tending to \(+\infty\), \[
 \frac{\log f(E_q(w))}{\log f(w)}\longrightarrow+\infty.
\] Consequently, for every fixed integer \(k\ge1\) and real \(N>0\), \[
 f(E_q(w))>\exp^{\circ k}\!\left(N\log^{\circ k}f(w)\right)
 \qquad\text{eventually}.
\] For \(k=1\) the right side is \(f(w)^N\). The structure \(\mathcal R_b\) defines \(b'\) on the open ray but admits no definable \(f\sim b^\alpha\) for any \(\alpha>0\), nor \(f\sim\log b\). It is not closed under asymptotic integration.

\emph{Proof.} The map \(w\mapsto b^{-1}(2b(w))\) has graph \(\mathrm{Eq}_b(v,w,w,w_0)\) in variables \((w,v)\). It exceeds \(E_q^{\circ j}(w)\) once \(b(w)>j\), and \(E_q^{\circ2}>\exp\) eventually. The same relation is definable in the Pfaffian closure by the proof of Theorem 5.3.

For the growth assertion put \(g=\log f\) on a sufficiently late ray. By o-minimality \(g\) is eventually strictly increasing and \(g(E_q(w))/g(w)\) has an extended limit in \([1,+\infty]\). A finite limit would give \(\log g(E_q(w))-\log g(w)=O(1)\). Since \(\log g(w)\to+\infty\), the consecutive ratios of \(\log g(w_i)\) would tend to one, using \(w_{i+1}=E_q(w_i)\). This violates the orbit ratio lemma, which applies by the orbit coding lemma. Apply the limit just proved to \(\log^{\circ(k-1)}f\), with the zeroth iterate interpreted as the identity. This function is definable and tends to infinity. The ratio of the \(k\)-fold logarithms therefore eventually exceeds \(N\), and applying \(\exp^{\circ k}\) gives the stated inequality.

Write \(v(w,c)=b^{-1}(b(w)+b(c))\). Its graph is definable by the same addition test. The right derivative in \(c\) at \(w_0\) equals \(b'(w_0)/b'(w)\), so \(b'\) is definable with a real parameter. Since \(b(w_i)=i\), either \(f\sim b^\alpha\) or \(f\sim\log b\) would give consecutive ratios tending to one on the orbit, again contradicting the orbit ratio lemma. Finally \(f'\sim b'\) would imply \(f\sim b\) by the integration argument of Corollary 5.2. \(\square\)

\textbf{Comparison with the two-group criteria.} Miller and Speissegger \cite[Proposition 3, p. 440]{MS} assume closure under asymptotic integration in the structure defining the continuous group law. They conclude that this structure defines an isomorphism to addition. Thus Theorem 5.3 already implies by contraposition that \(\mathcal R_b\) is not closed under asymptotic integration, as in the use of this criterion in \cite[p. 2]{Mi}. Corollary 5.4 gives a direct proof and identifies the witness \(b'\).

The hypotheses in \cite[Propositions 1 and 2]{MSt} concern the expansion by an order isomorphism \(\phi\) to addition. Here one may take \(\phi=\theta\). The expansion \((\mathcal R_b,\theta)\) is interdefinable with \((\mathbb R_{\exp},b)\), since \(b(w)=\theta(w-w_0)\) and conversely \(b\) defines both the relation and \(\theta\). It is o-minimal by the Pfaffian construction. The exponential boundedness hypothesis of \cite[Proposition 1]{MSt} fails by Corollary 5.4. Taking \cite[Proposition 2]{MSt} as stated would also exclude closure under asymptotic integration in \((\mathbb R_{\exp},b)\). This further conclusion does not follow by contraposition of \cite[Proposition 3]{MS} alone. In the larger structure \(b'\) has the exact primitive \(b\). We do not use the expanded-structure assertion in any proof.

\subsection{Common o-minimal expansions}\label{common-o-minimal-expansions}

\textbf{Corollary 5.5 (compatibility of two coordinates).} Let \(B\) be as above and let \(\widehat B\) be a coordinate for \(E_{\widehat q}\) satisfying the same hypotheses. Choose one of \(\mathcal U_B,\mathcal S_B,\mathcal R_b\) and independently one of the corresponding structures for \(\widehat B\). The two chosen structures are reducts, in the sense of definability with real parameters, of a common o-minimal expansion of the real field if and only if \[
 q=\widehat q\quad\text{and}\quad B-\widehat B\text{ is constant on a common tail}.
\]

\emph{Proof.} The structures \(\mathcal U_B\), \(\mathcal S_B\) and \(\mathcal R_b\) each define \(B'\) on a tail, by the proofs of Theorems 3.1 and 5.1 and by Corollary 5.4, respectively. The same holds for \(\widehat B\). Hence a common o-minimal expansion defines \(B'-\widehat B'\), whose sign is eventually constant, possibly zero. By the mean value theorem \(B-\widehat B\) is eventually monotone and thus has an extended real limit. This argument does not require definability of the difference itself.

By the conventions at the beginning of \cite[§8]{CKP}, the parameters may be arbitrary real numbers and each coordinate may be defined on any open right ray mapped into itself by its corresponding map. Restricting both coordinates to a sufficiently late common open ray therefore puts us directly under \cite[Theorem 8.3]{CKP}. The existence of the limit gives \(q=\widehat q\) and constancy of \(B-\widehat B\) there.

Conversely, the o-minimal Pfaffian closure of \(\mathcal S_B\) defines \(B\) on a tail by the proof of Corollary 5.2. An additive constant then gives \(\widehat B\) on that tail. Both coordinates on any missing compact intervals are available by restricted analyticity. The defining formulas for shifts, interpolants and equalities of differences now give all six structures. \(\square\)

\textbf{Corollary 5.6 (a continuum of counterexamples for each parameter).} For each fixed \(q\in\mathbb R\) there are continuum many o-minimal expansions of the real exponential field witnessing a negative answer to the two-group question, no two of which are reducts of a common o-minimal expansion of the real field.

\emph{Proof.} Fix a coordinate \(B\) for \(E_q\) as in §1. Following the periodic perturbation in \cite[Example 1.6]{CKP}, set \[
 B_\tau(x)=B(x)+\frac{\tau}{2\pi}\sin(2\pi B(x)),
 \qquad 0<\tau<1.
\] Periodicity gives \(B_\tau(E_q(x))=B_\tau(x)+1\), and \[
 B_\tau'(x)=B'(x)\bigl(1+\tau\cos(2\pi B(x))\bigr)>0.
\] Each \(B_\tau\) is therefore a real analytic Abel coordinate. Apply Theorem 5.3 to its normalized difference relation. For \(\tau\ne\delta\) the difference \(B_\tau-B_\delta\) is a nonzero multiple of \(\sin(2\pi B)\). It is nonconstant on every tail because \(B\) maps each sufficiently late ray onto a ray. Corollary 5.5 excludes a common o-minimal expansion for each pair. \(\square\)

For the same family, Corollary 5.5 also excludes a common o-minimal expansion of any two distinct finite-shift structures \(\mathcal U_{B_\tau}\), although each is exponentially bounded by Theorem 3.1. Compare \cite[Remark 8.5]{CKP} for structures naming the full Abel coordinates.

\section*{AI assistance}
ChatGPT 6.3 Astra (including work in Codex) developed the interpolation and growth strategy, regular-system and orbit proofs, ordered-group application, logarithmic growth estimate and compatibility criterion. It researched the literature, wrote and revised the manuscript, checked the arguments and prepared the TeX and PDF. Claude Opus 5.6 proposed a separate coordinate for the negative logarithm of the derivative, the fixed-point example, the consecutive-ratio lemma, the iterated growth comparison, the common-expansion question and the use of periodic perturbations. It reviewed the arguments, references and formatting and clarified the scope of prior work. Gemini 3.1 Pro reviewed successive drafts, including the growth and compatibility results and the family of counterexamples. These reviews were performed by AI.
\end{document}